\documentclass[12pt,letterpaper]{article}
\usepackage[margin=1.2in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Alternating symmetry, oriented circuits and exponential lower bounds}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\orb}{\operatorname{orb}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\per}{\operatorname{per}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cE}{\mathcal E}

\newcommand{\Ind}{\mathbf 1}
\newcommand{\st}{\log^*}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\allowdisplaybreaks
\title{Alternating symmetry, oriented circuits\\and exponential lower bounds}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Suppose that every even row permutation lifts to an automorphism of
a circuit computing determinant. Over any field of characteristic
different from two, even on permutation matrices, we prove lower
bounds of $(1-o(1))2^n$ gates and $(2-o(1))\binom n{\lfloor n/2\rfloor}$
for the maximum gate orbit. Independent even column symmetry
doubles the size lower bound. The proof follows a chain of oriented
subsets through the stabilizers along one path. This also determines
the leading constant for depth when the orbit budget is a polynomial
multiple of the middle binomial coefficient. The one-sided bounds
are separately sharp for unrestricted multiset operations.

For the permanent, simultaneous row and column relabeling by
independent alternating groups on $b$ disjoint five-element blocks
forces an orbit of size $2^{\Omega(b)}$. A directed modification of a
matching construction of Dawar and Wilsenach gives a pair of Boolean
matrices whose integer permanents differ by a power of two. We
transfer the bound to monomial-equivariant determinantal
representations, including coefficient extraction over Laurent series.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

Consider a circuit that recognizes the parity of a permutation given
by its permutation matrix. The output sees a single bit. What
intermediate objects must occur if the circuit treats all even
reorderings of its rows as symmetries? For a gate computing an
unordered collection of row data, the set of rows used might be
enough to describe the gate's orbit. We will find gates at many
successive cardinalities for which there must be two choices over
every set of rows. The extra bit records an orientation.

The question is motivated by the distinction between two natural
actions on the variables $x_{ij}$ of a matrix. Simultaneous
relabeling of the two indices preserves the determinant and the
permanent. Independent row and column permutations always preserve
the permanent, but their action on the determinant involves a
character. In characteristic zero Dawar and Wilsenach gave
polynomial-size circuits for determinant with simultaneous symmetry
\cite[Theorem 4.1]{DW25}. They proved an exponential lower bound
under independent alternating row and column symmetry
\cite[Theorem 5.1]{DWdet}. They asked how much symmetry is needed
and how it trades off against circuit resources.

The first part of this paper needs only the alternating action on
rows. The field enters the lower bound solely in distinguishing
$1$ from $-1$. The second part deals with permanent. Here no
permutation changes the function, so the orientation argument alone
cannot work. Instead we use a product of small simple groups, a
pair of directed graphs, and the inability of small supports to
retain enough local comparisons at once.

\subsection{Statements}

Write $[n]=\{1,\ldots,n\}$, $h=\lfloor n/2\rfloor$,
$B_n=\binom nh$ and $T=\sqrt{n\log n}$. Logarithms have base $e$
unless indicated. Let $A_n\le S_n$ be the alternating and symmetric
groups. Symmetry of a circuit requires each specified permutation of
the input symbols to extend to an automorphism of the labeled
circuit fixing the output. All the group actions on indices in our
statements act by this convention. Gate count includes inputs.
Depth counts edges. The maximum orbit is taken on gates under all
lifts of the specified permutations. In fact the lower bounds hold
after merging all syntactically equal expressions. Section~\ref{sec:model}
gives precise definitions.

\begin{theorem}[Orientation bounds]\label{thm:orientation}
Suppose the input symbols carry an $S_n$-action and each is fixed
by the pointwise stabilizer in $S_n$ of at most $c$ letters, for a
fixed $c$. Assume the circuit admits $A_n$ symmetry and its output
function on an $S_n$-stable domain changes under an odd permutation.
Its size and maximum orbit are at least
\[
 (1-o(1))2^n \qquad\text{and}\qquad (2-o(1))B_n
\]
respectively. For the determinant of an $n$ by $n$ matrix in
characteristic different from two, these conclusions hold under even
row permutations alone on the domain of permutation matrices.
With both even row and even column permutations acting independently,
the size lower bound becomes $(2-o(1))2^n$.
\end{theorem}

The depth statement uses an upper bound $M=M_n$ on each orbit.
An orbit bound is weaker than the same bound on the sum of the
sizes of the orbits. We optimize for these resources separately.

\begin{theorem}[Depth at a prescribed orbit budget]\label{thm:depth}
Under the hypotheses of Theorem~\ref{thm:orientation}, suppose
$M\ge 2B_n$ and $\log(M/B_n)/\log n\to a<\infty$. Then the depth
is at least
\[
 (I(a)-o(1))T,\qquad
 I(a)=\int_0^\infty\frac{dx}{1+\lfloor a+2x^2\rfloor}.
\]
More generally, for $M=2B_n\exp L$ with $\log n\le L=o(n)$,
the depth is
\[
 \Omega\!\left(\sqrt{n/L}\,\log(en/L)+\st n\right).
\]
For an ordered alphabet with one symbol per letter, unrestricted
multiset gates attain the one-action size and orbit bounds of
Theorem~\ref{thm:orientation} up to lower order terms, and the two
depth bounds here up to a lower order term and an absolute constant
factor, respectively. These upper bounds also apply to even row
symmetry for determinant by gathering each row into one symbol.
\end{theorem}

Here $\st n$ counts iterations of the natural logarithm to reach
at most one. The integrand has jumps at which an additional letter
can be distinguished at a cost comparable to the available orbit
budget. The second estimate is useful when the overhead exceeds
all fixed powers of $n$. The iterated logarithm term matters for
overheads approaching $\exp(\Theta(n))$ from below on the log scale.

\begin{theorem}[Block symmetry for permanent]\label{thm:per}
Let $b$ disjoint sets of five labels be prescribed in $[n]$.
Let $G=A_5^b$ permute each set independently, acting simultaneously
on rows and columns and fixing the remaining labels. In every field
of characteristic different from two, any $G$-symmetric circuit for
permanent on all Boolean matrices has a gate orbit of size at least
$2^{\Omega(b)}$ as $b\to\infty$, uniformly in $n\ge 5b$.
In particular simultaneous even relabeling of $[n]$ forces an orbit
of size $2^{\Omega(n)}$.
\end{theorem}

This lower bound applies to unrestricted multiset operations as
well. There are arithmetic circuits with maximum expression orbit
at most $25\cdot 10^b$ for the specified block action. We also
show that an affine determinantal representation respecting this
action by a monomial linear representation has order
$2^{\Omega(b)}$ (Theorem~\ref{thm:pencil}). One may even require
that only a specified Laurent coefficient agrees with the permanent.

\subsection{Context and scope}

The study of structural symmetry in circuit complexity grew in part
out of descriptive complexity \cite{Otto,AD}. In the support
method of Anderson and Dawar \cite{AD}, small circuits have gates
fixed by pointwise stabilizers of small sets. Dawar and Wilsenach
extended the method to subexponential orbits and alternating groups
\cite[Section 4]{DWdet}. Our stabilizer analysis operates at a
different scale. Around $2^n/\sqrt n$ one must retain the possibility
of a group interchanging the two parts of a bisection. Even after
passing to a subgroup preserving both sides there can be two
large independent alternating factors. We count how many exceptional
letters can remain outside those factors, and how rapidly the
exception count can change with depth.

The algebraic setting has its own structural characterizations.
Dawar, Pago and Seppelt \cite{DPS} connect symmetric algebraic
circuits to linear combinations of homomorphism polynomials of
bounded treewidth. Dwivedi, Pago and Seppelt \cite{DwPS} develop
corresponding descriptions using pathwidth and treedepth. Dawar,
Dwivedi, Pago and Seppelt \cite{DDPS} obtain depth hierarchies for
symmetric algebraic circuits. Our parameter is minimum depth at an
exponential orbit budget for a function sensitive to permutation parity. Arbitrary
operations can store a full multiset, so the matching constructions
do not provide arithmetic circuits of the same depth or size.
Pago \cite{Pago} studies size and block symmetry for a different
basis, modular counting gates.

For permanent we build on the parity construction of Cai, F\"urer
and Immerman \cite{CFI} and on the matching construction of
Dawar and Wilsenach \cite[Sections 7.2--7.3]{DW25}. Their
square-symmetric lower bound uses a bipartite adjacency matrix in
characteristic zero. Its permanent squares the matching count,
which can erase a distinction in positive characteristic. They
use independent actions on the two sides to obtain the odd
characteristic conclusion in \cite[Theorem 7.11]{DW25}, also
treated for independent alternating actions in
\cite[Section 6]{DWdet}. In \cite[Section 8]{DW25} they ask
whether simultaneous symmetry suffices in every odd characteristic.
Theorem~\ref{thm:per} answers that question affirmatively. We retain their forward
incidence relation and direct the reverse relation so that the second
factor is a fixed power of two. The block group in
Theorem~\ref{thm:per} also requires a support estimate for direct
products and a way to realize the local maps by even permutations
of five labels.

The game interpretation of supports is related to the bijection
games of Hella \cite{Hella} and their restricted variants
\cite{DWdet}. We give a direct proof using extensions of maps on
whole blocks. This also permits an application to conjugation of
matrix pencils, related to \cite[Section 7.4]{DW25} and to the
study of equivariant determinantal complexity in \cite{LR}. In
another direction Zhou \cite[Theorem 20.3]{Zhou} transfers a
symmetric permanent lower bound by specialization to a question
about canonical representatives. The distinction between
arbitrary circuits and circuits admitting specified lifts is
essential throughout. For example the unrestricted constructions
for weighted matchings in \cite{Curt} impose no such lift
requirement. None of our lower bounds settles unrestricted
arithmetic circuit complexity.

\section{Circuit syntax and the action on expressions}\label{sec:model}

\subsection{Conventions}

A circuit is a finite directed acyclic multigraph with a designated
output vertex. Input gates carry symbols from a set $\mathcal X$.
Other gates carry operations, including zero-argument constants.
A wire has a label from a fixed set. The inputs to an operation form
a finite multiset of pairs
\[
             (\text{wire label},\text{value at the child}).
\]
Equal pairs retain multiplicity. The operation is a fixed function
on such multisets. Distinct labels allow ordered ports. We may
take values in a common set using disjoint unions of types. No
permutation acts on the operation names, constants, wire labels or
values. In the arithmetic case addition and multiplication use
a single wire label. Circuits with a promise must be defined on
the promised inputs, including all gates used on them. We may
complete partial operations elsewhere by a fixed default.

A group on $\mathcal X$ acts on input assignments by
$(\pi X)(x)=X(\pi^{-1}x)$. A lift is a graph automorphism taking a
symbol $x$ to $\pi x$, preserving all other labels and fixing the
output. If a permutation acts trivially on the symbols, it may
still have many lifts. We require existence separately for each
permutation in the indicated group. Write an expression recursively
as a symbol or as a pair consisting of an operation and the multiset
of labeled child expressions. Thus repeated occurrences of a
subexpression are identified for the purpose of counting distinct
expressions, but the number of incoming copies at each gate is
retained. Denote the set of realized expressions by $\cE$ and the
output expression by $e_0$.

\begin{lemma}[Formal action]\label{lem:syntax}
Suppose every element of $G$ lifts. Renaming symbols acts on
$\cE$, fixes $e_0$, and satisfies
\[
       (\pi e)(\pi X)=e(X).
\]
Each expression orbit is the image of a gate orbit under lifts.
The depth of an expression equals the maximum length of a path
from a leaf to any gate realizing it.
\end{lemma}
\begin{proof}
An induction from the inputs shows that every lift of $\pi$ takes a
gate realizing $e$ to one realizing $\pi e$. Renaming composes even
if the selected lifts do not. The same induction proves the assertion
about values since evaluation respects multiplicities. For any
fixed gate every translate of its expression is attained by a lift,
and every lift maps to such a translate. The path statement follows
recursively by taking the maximum child depth and adding one at
each nonleaf.
\end{proof}

For a larger group such as $S_n$ we can always rename a formal
expression, regardless of whether the renamed expression occurs.
If a function changes under an odd permutation on a stable domain,
its output expression must move under that permutation. Conversely
an expression may change syntactically without changing its value.
All orientation lower bounds below use only syntactic movement.

\subsection{The parity test}

For $U\subseteq[n]$ let $S_U$ denote permutations of $U$ fixing
its complement pointwise and $A_U$ its even subgroup. A
\emph{witness} for $e$ is a set $U$ such that $A_U$ fixes $e$
but $S_U$ does not. A support of an input symbol $x$ is a set $D$
such that $S_{[n]\setminus D}$ fixes $x$.
A symbol with support size at most $c$ has no witness of size
$c+2$ or larger. Indeed a transposition of two unused letters
together with $A_U$ generates $S_U$. A constant has no witness.

\begin{lemma}[First loss of odd symmetry]\label{lem:child}
If $W$ witnesses an internal expression, some child $f$ has no odd
fixer in $S_W$.
\end{lemma}
\begin{proof}
If every child has an odd fixer in $S_W$, each child's $A_W$-orbit
is its entire $S_W$-orbit by the index two property. For each
wire label, child multiplicity is constant on $A_W$-orbits by the
hypothesis on the parent. Thus it is constant on $S_W$-orbits.
This would make $S_W$ fix the parent.
\end{proof}

When $A_n$ fixes $e_0$, there are two possibilities. Either $[n]$
witnesses $e_0$ or all of $S_n$ fixes it. In the latter case the
DAG of distinct subexpressions below $e_0$, with the same wire
multiplicities as in the expressions, is itself $S_n$-symmetric.
It has no greater size or depth. To see this, every symbol
renaming fixing the root takes its full set of subexpressions to
itself, and inclusion of a labeled child with its multiplicity is
preserved by the renaming. Thus the orientation argument also
has content for functions invariant under the larger group. Either
an even-symmetric computation incurs the cost of a syntactic
orientation or it already admits a fully symmetric realization
in the multiset model.

\begin{example}
On an $n$ by $n$ matrix take $\pi x_{ij}=x_{\pi(i),j}$. The
symbol $x_{ij}$ has support $\{i\}$. The determinant of the
identity matrix is $1$, and swapping rows $1,2$ changes it to
$-1$. The two matrices belong to the permutation-matrix promise.
The same argument works for a Boolean output indicating whether
the permutation is even. Under simultaneous relabeling of both
indices the determinant has trivial character, so this test
gives no such conclusion.
\end{example}

\section{Subgroups near the central binomial coefficient}\label{sec:group}

We give the estimates in detail because small differences in the
index of an imprimitive subgroup affect the depth constant.
Throughout, a \emph{supported} alternating group on $U$ means the
actual subgroup $A_U$ fixing every point outside $U$. Having the
alternating group merely in the projection onto $U$ would not
suffice.

\subsection{Preliminaries}

We use Bochert's theorem in its base-size form
\cite[Section 3.3]{DM}. A primitive subgroup $P\le S_t$ missing
$A_t$ has index at least $\lfloor(t+1)/2\rfloor!$. Indeed a
base of size at most $\lfloor t/2\rfloor$ bounds the order by the
number of injections of that many letters into $[t]$. The weaker
estimate $\log[S_t:P]\ge (t/2)\log t-O(t)$ will suffice.

If $P$ is transitive imprimitive with $q$ blocks of size $d\ge2$,
then $t=dq$ and
\begin{equation}\label{eq:wreath}
 [S_t:P]\ \ge\ \frac{t!}{(d!)^q q!}.
\end{equation}
For $q=2$ the right hand side is $B_t/2$. For $q\ge3$ it is at
least $\exp(t\log 3-o(t))$, uniformly in $q$. In fact for bounded
$q$, Stirling's formula gives $t\log q-O_q(\log t)$ for the
logarithm. Along a sequence with $q$ tending to infinity the
elementary bounds $d!\le d^d$, $q!\le q^q$ and $t!\ge(t/e)^t$
give a logarithm at least $(t-q)\log q-t$, which divided by $t$
tends to infinity. This proves the uniform assertion by passing to
subsequences.

\begin{lemma}[Large projection]\label{lem:projection}
Suppose $H\le S_n$ has an orbit of size $t>n/2$, $t\ge5$, with
projection $P\ge A_t$. Then $H$ contains the supported alternating
group on this orbit.
\end{lemma}
\begin{proof}
Put $j=n-t$. The subgroup of $H$ fixing the other $j$ letters
pointwise projects to a normal subgroup of $P$. If the image does
not contain $A_t$, its intersection with $A_t$ is trivial by
simplicity. The commutator of these two normal subgroups is
therefore trivial. A permutation centralizing $A_t$ fixes each
point since the stabilizer of that point in $A_t$ fixes no other
point. Thus the image would be trivial, forcing $|H|\le j!$,
whereas $|H|\ge t!/2>j!$.
\end{proof}

For small ordinary supports the following version of the small
index test is convenient. We include the proof to identify the
exception in the exact range used here. Compare the general
small-index results in \cite[Section 5.2]{DM}.

\begin{lemma}[Small index]\label{lem:smindex}
For $n$ sufficiently large, let $1\le k\le h$ and $H\le A_n$
satisfy $[A_n:H]<\binom nk$. Then either $H$ preserves a set of
size $j<k$ and contains the supported alternating group on its
complement, or $H$ is transitive and preserves an unordered
partition into two equal parts. The latter alternative requires
even $n$ and has index at least $B_n/2$.
\end{lemma}
\begin{proof}
If all orbits have size at most $h$, the product of their
factorials is at most $h!(n-h)!$. This follows by transferring
units from smaller to larger parts until the cap is reached.
The ambient product of symmetric groups contains an odd
permutation as soon as some orbit has size at least two.
Intersecting with $A_n$ halves its order. Hence the index is at
least $B_n$, also clear when all orbits are singletons.

Let the largest orbit have length $t=n-j>n/2$. If $P$ is its
projection, then
\begin{equation}\label{eq:projection}
 [A_n:H]\ \ge\ \tfrac12\binom nj [S_t:P].
\end{equation}
Bochert's bound excludes a primitive $P$ missing $A_t$, uniformly
for $t>n/2$. If $P$ is imprimitive and $j\ge1$, use
\eqref{eq:wreath}, which is at least $B_t/2$ for large $t$.
Pascal's identity gives $B_n\le 2^j B_t$. Also
$\binom nj/2^j\ge n/2$ on $1\le j\le h$ for large $n$ by log
concavity and the endpoint estimates. Thus
\eqref{eq:projection} again exceeds $B_n$. When $j=0$,
\eqref{eq:wreath} leaves only a bisection. Its full stabilizer in
$S_n$ contains odd permutations, so its index in the alternating
group after intersection is still $B_n/2$.
In the remaining case apply Lemma~\ref{lem:projection}. Stabilizing
the complementary $j$-set costs index at least $\binom nj$, giving
$j<k$.
\end{proof}

\subsection{Concentration of the orbits}

For $u=h-D$ and $0\le D=o(n)$ Stirling's formula gives
\begin{equation}\label{eq:stirl}
 \log\frac{B_n}{\binom nu}
 =\frac{2D^2}{n}+O\!\left(1+\frac{D^4}{n^3}\right).
\end{equation}
Indeed the entropy function $H(x)=-x\log x-(1-x)\log(1-x)$
has expansion $H(1/2-y)=\log2-2y^2+O(y^4)$, and the half-integer
rounding changes the main term by $O(1)$. The bounded error from
the Stirling prefactors is uniform here.
We also use, for all $0\le D\le h$,
\begin{equation}\label{eq:ratio}
 \log\frac{B_n}{\binom n{h-D}}
 =\sum_{i=0}^{D-1}\log\frac{n-h+i+1}{h-i}
 \ \ge\ \frac{D^2}{n+1}.
\end{equation}
Apply $\log(x/y)\ge (x-y)/x$ termwise.

Let $b=h-o(n)$ with $b\le h$ be an integer threshold. Suppose
$H\le A_n$ and $[A_n:H]\le M$, with $\log M=n\log 2+o(n)$.
If $H$ has an orbit of size $t>n-b+1$, project to it. By
Lemma~\ref{lem:projection} and Bochert's theorem we get either a
supported alternating group of degree at least $n-b+2$ or an
imprimitive projection. In the latter case three or more blocks
are impossible. In fact, for $x=t/n\in[1/2,1]$ the exponential rate
of the lower bound in \eqref{eq:projection} is at least
\[
 H(x)+x\log3-o(1)>\log2+\eta
\]
for an absolute $\eta>0$ and large $n$, by concavity and the two
endpoints. We use $H(1)=0$ for this display.
For a bisection take the kernel of the permutation of the two
parts. The resulting subgroup has index at most two in $H$ and
all its orbits have size at most $h$.

Consequently, apart from the large supported alternating group, we
have a subgroup $J\le H$ with $[H:J]\le2$ such that its largest
orbit has size $t\le n-b+1$. Here $t$ now refers to $J$.
Moreover $J=H$ whenever this $t$ is greater than $h$.
If $t\le h-d$, $d\ge1$ and $d=o(n)$, the factorial concentration
argument with cap $h-d$ gives
\[
 \frac{[A_n:J]}{B_n}
 \ \ge\ \frac{h!(n-h)!}{2(h-d)!^2(n-2h+2d)!}
 \ \ge\ \exp\big(2d\log(n/d)-O(d)\big).
\]
For the second inequality the two factorial ratios in the numerator
provide $2d+(n-2h)$ factors of size at least $n/3$. The denominator
left over is at most twice $(2d+1)^{2d+(n-2h)}$.
If $t\le h-\epsilon n$ along a subsequence, apply the same first
inequality with $d=\lfloor\epsilon' n\rfloor$ for a sufficiently
small fixed $\epsilon'>0$, $\epsilon'<\epsilon$. The same
factor estimates give an exponential excess, a contradiction.
Thus $t=h+o(n)$.

Let $V$ be this largest orbit, $u=\min(t,n-t)$ and put
\[
             Q=\frac{4M}{\binom nu}.
\]
Inside $S_V\times S_{[n]\setminus V}$ the index of $J$ is at
most $Q$. For each of the two factors the intersection of $J$
with the supported alternating group has index at most $Q$ in that
group, by injection of coset spaces.
Suppose $r=o(n)$ is a nonnegative integer with
$Q<\binom u{r+1}$. Lemma~\ref{lem:smindex} applies on each side,
with the bisection exception excluded by the subexponential
threshold $\binom u{r+1}$. We obtain two disjoint supported
alternating groups on blocks of sizes
\[
                       t-i,\quad n-t-j,\qquad 0\le i,j\le r .
\]
Each such block is the unique largest orbit on its side of the
respective intersection. These intersections are normal in $J$,
so $J$ preserves both blocks. In particular
\begin{equation}\label{eq:loss}
                  \binom ti\binom{n-t}j\le Q.
\end{equation}
If $t<h$, the second block has size at most $t$ because it lies
in one orbit of $J$. Therefore $h-t\le j$ and
$t-i\ge h-i-j$. This observation avoids counting the same loss
twice in the next lemma.

\begin{lemma}[Cuts through the central range]\label{lem:cuts}
Let $H\le A_n$ have index at most $M$ in each of the following
regimes. In all three cases one possible outcome is a supported
alternating group of degree at least $n-b+2$. Otherwise the
following conclusions hold for sufficiently large $n$.
\begin{enumerate}
\item\label{cut:one} For $M=C2^n$ with $C>0$ fixed and
$h-T/5\le b\le h$, the group contains the supported alternating
groups on two complementary parts of sizes at least $b$, or
preserves two parts of sizes $b-1,n-b+1$ and contains their
supported alternating groups.
\item\label{cut:two} For $M/B_n=n^{a+o(1)}$, $a\ge0$ fixed,
write $x=(h-b)/T$. On any fixed compact subset of
$\{x\ge0:a+2x^2\notin\ZZ\}$ there are two disjoint supported
alternating groups omitting in total at most
$r=\lfloor a+2x^2\rfloor$ points, each of degree at least $b-1-r$.
\item\label{cut:three} For $M=2B_n e^L$, $\log n\le L=o(n)$,
and $0\le h-b\le\sqrt{nL}$, put
$R=\lceil K L/\log(n/L)\rceil$ for a sufficiently large absolute
constant $K$. There are two disjoint supported alternating groups
omitting at most $2R$ points in total, each of degree at least
$b-1-2R$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the first regime the factorial bound with $d=1$ excludes $t<h$
since $M/B_n=O(\sqrt n)$. Thus $u\ge b-1$. By \eqref{eq:stirl}
and $B_n=\Theta(2^n/\sqrt n)$,
$\binom nu\ge 2^n n^{-3/4}$ for all large $n$. Hence $Q=o(n)$ and
we can take $r=0$. If one side has size $b-1$, the other has
size $n-b+1>h$, so $J=H$.

In the second regime the same factorial bound at any sufficiently
large fixed $d$ gives $h-t=O(1)$ when positive. Thus
$h-u\le h-b+O(1)$. It follows from \eqref{eq:stirl} that
$Q\le n^{a+2x^2+o(1)}$. The distance from the integer jumps on
the compact set is positive, so $Q<\binom u{r+1}$. Since $r$ is
bounded, \eqref{eq:loss} forces $i+j\le r$. When $t\ge h$ we
have $t\ge b$ and $n-t\ge b-1$. When $t<h$ use the observation
after \eqref{eq:loss}. This gives the asserted degrees.

For the last regime write $y=n/L\to\infty$. The quantity $R$ is
$o(\sqrt{nL})$ and $R\log(n/R)\ge KL/2$ eventually for each
fixed $K$. The factorial bound at $d=R$ therefore forces
$t>h-R$ for large enough $K$. Now
$h-u\le\sqrt{nL}+1+R$. By \eqref{eq:stirl}, $\log Q\le C_0 L$
with a constant $C_0$ independent of fixed $K$ for large $n$.
On the other hand
\[
 \log\binom u{R+1}\ge (R+1)\log(u/(R+1))\ge KL/2
\]
eventually, since $\log(u/(R+1))\sim\log y$. Increase $K$ once
to make $K/2>C_0$. Both individual losses are then at most $R$,
and the claimed bounds follow.
\end{proof}

\section{Oriented orbits along one path}\label{sec:path}

Let the root have witness $[n]$. Suppose all $A_n$-orbits of
expressions have size at most $M$. We now use the three group
estimates at gates found by a stopping rule.

\subsection{The stopping rule}

Start at an expression having some witness of size at least $b$,
where $b=h-o(n)$ and $b\le h$. Descend to any child having
\emph{any} witness that large while possible. Finiteness ensures
termination. At the stopping gate choose a witness $W$ with
$|W|\ge b$. Since the input supports have bounded size, the
stopping gate is internal for large $n$. By
Lemma~\ref{lem:child} there is a child $f$ fixed by no odd
permutation supported on $W$.

Apply Lemma~\ref{lem:cuts} to $H=\Stab_{A_n}(f)$. Every supported
alternating group $A_U\le H$ of degree at least $b$ must have
$S_U$ fixing $f$ in the ambient expression space, by the stopping
condition. If $|U|\ge n-b+2$ then $|U\cap W|\ge2$, which gives
a forbidden transposition. Thus this alternative is impossible.
When there are two supported blocks omitting only $o(n)$ letters,
at least one meets $W$ in two or more letters. Such a block must
itself witness $f$. In particular we can restart the descent at
$f$ with any threshold at most the guaranteed size of that block.
This move has consumed at least one edge. Every subsequent move
continues on the same path.

\subsection{Counting the gates}

Use $M=2^n$. If some expression orbit already exceeds this value,
both lower bounds hold for all sufficiently large $n$. Otherwise,
case~\ref{cut:one} of Lemma~\ref{lem:cuts} applies. In the
two-block outcome it is impossible for both blocks to have size
at least $b$ since one is a witness for $f$. The stabilizer
therefore preserves complementary parts $U,V$ of sizes $b-1$ and
$n-b+1$. The action of $S_V$ fixes $f$ and $U$ witnesses $f$.
In fact
\[
                     \Stab_{A_n}(f)=A_U\times A_V.
\]
Both supported groups lie in the stabilizer. Any extra element
would act oddly on both parts. Composing with the inverse of its
$V$-component, which also fixes $f$, would produce a forbidden
odd symmetry of $U$. This proves the equality. In particular
\begin{equation}\label{eq:exact}
                     |\orb_{A_n}(f)|=2\binom n{b-1}.
\end{equation}
The orbit has the cardinality of the set of oriented
$(b-1)$-subsets. Equivariantly, it is that set, since $A_n$
acts transitively and the stabilizers agree.

Begin at $b=h$ and repeat with thresholds decreasing by one to
$h-w$, where $w=\lfloor T/5\rfloor$. Equation~\eqref{eq:exact}
at the first step gives $(2-o(1))B_n$. The orbit sizes found are
strictly decreasing, hence these are disjoint orbits. Their total
size is
\begin{equation}\label{eq:sum}
             2\sum_{j=h-w-1}^{h-1}\binom nj=(1-o(1))2^n .
\end{equation}
Indeed the binomial distribution with parameters $n,1/2$ has
variance $n/4$. Chebyshev's inequality makes the mass beyond
distance $w$ from the middle $o(1)$, and either one or two central
levels have mass $O(1/\sqrt n)$. This proves the single-action
assertions of Theorem~\ref{thm:orientation}. The argument in fact
gives the same path whenever the maximum orbit is at most $C2^n$
for fixed $C$.

\subsection{The integral in the depth bound}

Assume $M/B_n=n^{a+o(1)}$. For a compact interval $[u,v]$ in
the domain of case~\ref{cut:two}, the new witness has size at least
$b-q$, where $q=1+\lfloor a+2x^2\rfloor$ is constant on this
interval. Start at the largest integer $b$ with
$(h-b)/T\in[u,v]$ and decrease by $q$ on each step while still
in the interval. This uses at least $(v-u)T/q-O(1)$ edges.
For finitely many disjoint intervals with positive gaps, ordered
from left to right, the last available witness from one interval
is large enough to begin the next for all sufficiently large $n$.
The first may begin at the root regardless of the left endpoint.

Divide by $T$ and take the lower limit. On any bounded interval
there are finitely many jumps. Removing neighborhoods of those
jumps with arbitrarily small total length and then restoring them
in the limit gives the integral over that bounded interval. Since
the integrand is $O(x^{-2})$ at infinity, letting the interval
increase gives $I(a)$. This argument includes the case where
$a$ is an integer and $0$ is excluded from the group estimate.

In case~\ref{cut:three}, decrease the threshold by $1+2R$
through a window of width $\sqrt{nL}$. The number of edges is
at least
\[
 \left\lfloor\frac{\sqrt{nL}}{1+2R}\right\rfloor
      =\Omega\!\left(\sqrt{n/L}\log(en/L)\right),
\]
since $L/\log(n/L)\ge1$ and $n/L\to\infty$. A second argument
will supply the iterated logarithm term.

\subsection{A group estimate away from the middle}

We record the simple-group fact used several times below.

\begin{lemma}[Subdirect products]\label{lem:subdirect}
A subgroup projecting onto every factor of a finite product of
nonabelian simple groups is a direct product of diagonal copies
on disjoint classes of isomorphic factors. The identifications on
each class may involve automorphisms.
\end{lemma}
\begin{proof}
Project away the last coordinate and apply induction. The kernel,
viewed in the last factor, is normal in that factor, hence either
full or trivial. In the full case the last coordinate is free. In
the trivial case the group is the graph of an epimorphism from the
earlier diagonal product to the last factor. The images of the
simple direct factors commute and are normal, so precisely one has
full image, and its map is an isomorphism.
\end{proof}

This is the usual diagonal description of subdirect products. See
also \cite{JPyber} for the case of a power of a single simple
group.

\begin{lemma}[A supported factor at large index]\label{lem:far}
For $H\le S_m$ let $p$ be the largest size of a set $U$ with
$|U|\ge5$ for which $A_U\le H$. Put $p=1$ if there is no such
set. Then
\[
               \log[S_m:H]\ \ge\ \frac m2\log(m/p)-O(m)
\]
with an absolute implied constant.
\end{lemma}

\begin{proof}
In every nonsingleton orbit choose a block of minimum size among
blocks of size at least two, allowing the whole orbit, and use all
its translates as a block system. The setwise stabilizer acts
primitively on the chosen block. Indeed it is transitive there,
and any smaller nontrivial block for it would be a block for $H$,
since translates outside the given block are disjoint from it.
Let $a_i$ be the sizes of all blocks including singleton orbits.

The logarithm of the order of the action permuting the blocks is
at most
\[
               \sum_i \tfrac12 a_i\log(m/a_i).
\]
An orbit of $q$ blocks of size $a\ge2$ contributes at most
$\log(q!)\le q\log q\le(qa/2)\log(m/a)$, and fixed points cost
nothing. Pass to the kernel on blocks. Project it to all blocks
of size less than five and all blocks whose primitive action
misses the alternating group. By Bochert and Stirling this costs
at most
\[
              \sum_{i\ \mathrm{projected}}\tfrac12 a_i\log a_i+O(m)
\]
in log order. Take the kernel of this projection and then the
kernel of the signs on the remaining blocks, the latter costing
at most $m\log2$.

The remaining subgroup is normal in $H$. In fact each family
of blocks removed is $H$-invariant, and the condition of even
action on all remaining blocks is preserved by conjugation.
Its projection to each such block is contained in the alternating
group and normal in the primitive action there. Hence the
projection is trivial or the whole alternating group.
Lemma~\ref{lem:subdirect} applies to the nontrivial projections.
Each diagonal class on at least two blocks costs at most
$\sum_i(a_i/2)\log a_i$ over that class. A singleton class instead
gives a supported alternating group, so the additional cost beyond
$(a_i/2)\log a_i$ is at most $(a_i/2)\log p$.
Combining all estimates gives
\[
               \log|H|\le \tfrac12m\log m+\tfrac12m\log p+O(m).
\]
Subtract from $\log(m!)$.
\end{proof}

For the additional depth bound start directly with witness $W$
and take a child $f$ from Lemma~\ref{lem:child}. Put $m=|W|$.
Its stabilizer in $A_W$ has index at most $M$ there, and hence
index at most $2M$ in $S_W$. Lemma~\ref{lem:far} gives
\[
 \frac n p\le\frac n m\exp\!\left(O(1)+\frac{2\log(2M)}m\right)
              \le \exp(C n/m)
\]
for an absolute $C$ in the regime of Theorem~\ref{thm:depth}.
If $p>1$ the supported alternating group found yields a witness
of size $p$ for $f$, since $f$ has no odd fixer on $W$.
If $p=1$ terminate. Termination also occurs at a leaf, where
the witness size is bounded by $c+1$. Starting at $n/m=1$, we
must therefore reach at least $n/(c+1)$. The map $x\mapsto e^{Cx}$
increases $\st x$ by at most a constant for $x\ge1$, since
$Cx\le e^x$ for all sufficiently large $x$. This requires
$\Omega(\st n)$ steps. The maximum of the two lower bounds is
at least half their sum, proving the depth lower bounds.

\section{Constructions with unrestricted values}\label{sec:upper}

This section gives matching bounds for the one-action model.
We allow an operation to return an entire multiset together with
a sign. Complexity counts gates and paths, with no separate bound
on the size of a value, the number of wires or the complexity of
an operation. In all constructions we assign distinct operation
names to distinct roles and sizes, retaining a common name within
each role of a given size. Thus even the automorphisms acting
trivially on inputs cannot move a gate to a different such family.
Our bounds on the number of gates per family control the orbit
under all lifts.

\subsection{Orientation data}

Let $z_i$, $i\in[n]$, be input values in a totally ordered alphabet.
For each set $U$ of size $k\ge2$ an orientation is an ordering
modulo even reordering. A singleton has its unique order.
The summary of an oriented set is the multiset of its values and
a sign. This sign is zero if any value is repeated, and otherwise
is the sign of sorting the values listed in the oriented order.
Changing the representative preserves the sign.

Two assignments with the same summary for the standard orientation
of $[n]$ are in the same $A_n$-orbit. With distinct values, the
sign determines the parity of the unique comparing permutation.
With a repetition, composing with a transposition of equal entries
adjusts the parity. Conversely an even permutation preserves both
components. Thus any $A_n$-invariant function on an invariant
promise factors through this summary. An order on row tuples
can be chosen independently of the permutation of rows, so the
same statement applies to matrices. No comparisons of column
labels are needed under the row action.

There are two useful ways to compute summaries.
\begin{enumerate}
\item For an ordered sequence of disjoint oriented pieces, concatenate
their orders. The summary for this orientation is obtained by
adding the multisets. In the absence of ties, multiply their signs
by the sign of the shuffle merging the individually sorted lists.
This follows by factoring the sorting permutation into the local
sorts and the merge. On ties the sign is zero.
\item For $k\ge3$ one can use all one-letter deletions. To orient a
deletion put the omitted letter last in a representative of the
given orientation and drop it. There are at least two other letters,
so a representative exists, and any two such choices differ by
an even permutation on the remaining letters. Add the child
multisets and divide all multiplicities by $k-1$, since each
letter occurs exactly that many times. On distinct values the
child missing the largest value has exactly the desired sorting
sign. Appending the largest value last creates no inversion.
\end{enumerate}
At size two use two ordered ports; at size one the value alone
suffices. These recipes commute with renaming, and any malformed
collection of child values may be assigned a fixed default.

\begin{proposition}\label{prop:upper}
Every such $A_n$-invariant function admits an $A_n$-symmetric
circuit of size $(1+o(1))2^n$ or less, with largest orbit at most
$2B_n$ for all sufficiently large $n$.
\end{proposition}
\begin{proof}
Compute the summaries of all oriented sets of sizes $2$ through
$\lceil n/2\rceil$ by deletion. For each ordered pair of complementary
halves of sizes $h,n-h$ with orientations concatenating to the
standard orientation of $[n]$, use one combining gate. The ordered
pieces have distinct port labels. There are $2B_n$ such gates for
$n\ge4$. They all compute the desired standard summary. A final
gate reads their common answer and applies the desired function.
Permuting letters evenly preserves the family of pairs including
the concatenation condition, and the wires at all other levels
are transported by any permutation. These actions supply actual
lifts. Counting the gates gives at most
\[
             n+2\sum_{k=2}^{\lceil n/2\rceil}\binom nk+2B_n+1
                   =(1+o(1))2^n.
\]
Every level separately has size at most $2B_n$. For matrix inputs
add $n^2$ entry gates and a collection level with one gate per row,
using fixed column ports. Neither addition affects the asymptotic
size or the orbit bound.
\end{proof}

\subsection{Marked subsets for a polynomial overhead}

For depth we vary the encoding of the summary. Assume $M\ge 2B_n$
and $M/B_n=n^{a+o(1)}$, with $a$ fixed. For each integer
$2\le k\le\lceil n/2\rceil$ define
\begin{equation}\label{eq:mark}
 r(k)=\min\left\{k-2,\left\lfloor
       \frac{\log(M/(2\binom nk))}{\log n}
                                  \right\rfloor\right\}.
\end{equation}
An encoding for size $k$ consists of an oriented core of size
$k-r(k)$ followed by an ordered list of $r(k)$ further letters
in the $k$-set. Concatenation determines the orientation of the
set. The number of encodings over all sets at this level is
\[
       2\binom nk k(k-1)\cdots(k-r(k)+1)
                  \ \le\ 2\binom nk n^{r(k)}\le M .
\]
For a given oriented set each choice of the ordered list leaves
exactly one orientation of the core. Thus the redundancy is the
same for every oriented set of size $k$.

Use one gate for each encoding. Read the trailing values by
individual ordered ports. If the core has size two, read its two
values by ports as well. Otherwise take as further children all
encodings of all prescribed oriented one-letter deletions of the
core. These wires may share one label. The deletion rule applies
after dividing multiplicities by the common redundancy of this
smaller level, as well as the factor in the deletion rule itself.
In particular the children missing the largest value give identical
signs, so no choice of a specific redundant copy is needed. Append
the trailing values using the shuffle rule inside this single gate.
Aggregate the encodings of each of the two top sizes into ordinary
oriented summaries in one extra level. The top combination is as
in Proposition~\ref{prop:upper}. All encodings and all incidences
are preserved by renaming, and the aggregations and top levels
obey the same cap. When the top sizes coincide a single level of
aggregations suffices.

For an upper bound on depth follow a branch from either half.
Except for a bounded number of terminal and initial steps, the
size decreases by $1+r(k)$. On a fixed compact range of
$x=(h-k)/T\ge0$ away from the jumps of $a+2x^2$, equations
\eqref{eq:stirl} and \eqref{eq:mark} give exactly
$1+\lfloor a+2x^2\rfloor$ for this decrement. The possible initial
size $h+1$ costs at most one extra step. The number of steps in
a closed interval of length $\lambda$ with constant decrement
$q$ is at most $\lambda T/q+1$. Jumps of the decrement may be
covered by intervals of arbitrarily small total length where the
crude bound of one step per integer suffices.

For the remaining range put $D=h-k\ge X T$, $X\ge1$.
Until the cap $k-2$ in \eqref{eq:mark} makes the core terminal,
\eqref{eq:ratio} gives a decrement at least
$D^2/((n+1)\log n)$. A dyadic interval $D_0\le D<2D_0$ costs
$O(1+n\log n/D_0)$ steps. Summing over $D_0=2^j XT$ gives
$O(T/X+\log n)$. First taking the upper limit divided by $T$,
then shrinking the jump neighborhoods and letting $X$ increase,
gives the upper bound $(I(a)+o(1))T$.

\subsection{Larger overheads}

Suppose $M=2B_n e^L$, $\log n\le L=o(n)$. The ordered lists in
the previous construction pay for each marked letter separately.
To reduce the cost at larger distances we use two oriented pieces
whose internal orders are retained only up to parity.

For $n/8<k\le\lceil n/2\rceil$ put
\[
 U=L+\frac{(n/2-k)^2}{n},\qquad
 s=\min\!\left\{\left\lfloor\frac k2\right\rfloor,
         \max\!\left(1,\left\lfloor\frac{c_0 U}{\log(en/U)}
                              \right\rfloor\right)\right\},
\]
where $c_0>0$ is an absolute small constant. If $s=1$, use the
ordinary deletion rule. Otherwise, for each oriented set use a
helper gate for each ordered split into oriented pieces of sizes
$k-s,s$ concatenating to its orientation. Pool the common answer.
In total the helper count at size $k$ is at most
$4\binom nk\binom ks$. The split construction uses at most two
levels per step.

We verify that the helpers respect $M$. Write $z=\log(en/U)$,
which is at least one for large $n$. Using monotonicity of
$w\log(en/w)$ for $w\le n$ gives, when $s\ge2$,
\[
 \log\binom ks \le s\log(en/s)
 \le c_0U\left(1+\frac{\log(z/c_0)}z\right)\le U/4
\]
for sufficiently small $c_0$. From \eqref{eq:ratio} and rounding
of $h$ we have
\[
         L+\log(B_n/\tbinom nk)\ \ge\ U-O(1).
\]
Thus even the constant factor in the helper count is absorbed,
since $L\to\infty$. Each collection of pooled oriented summaries
has at most $2B_n$ gates.

On either branch the size drops by at least $s$. Throughout
this range $s=\Omega(U/\log(en/U))$, since $k>n/8$ and
$U\le n$ eventually. Within distance $\sqrt{nL}$ of $n/2$ the
number of steps is
$O(1+\sqrt{n/L}\log(en/L))$. In a dyadic interval of distances
$[D,2D)$ beyond this the cost is at most
\[
               O\!\left(1+\frac nD\log(en^2/D^2)\right).
\]
The sum of the nonconstant terms is bounded by a geometric series
times its first term, and the number of intervals is
$O(1+\log(n/L))$. This yields the desired bound down to size $n/8$.

For $2\le k\le n/8$ take
\[
                d=\min\{k,\lfloor \exp(n/(5k))\rfloor\}.
\]
Use ordered splits into $d$ pieces of prescribed sizes differing
by at most one, and use all compatible choices of orientations.
If all parts are singletons, the order of the parts gives the
orientation, so both orientations of the parent are still realized.
Across both orientations the number of helpers at this size is
bounded by
\[
 \binom nk d^k 2^d
 \le\exp\{n(H(1/8)+1/5+(\log2)/8)\}<2^n .
\]
The last strict inequality follows by substituting the binary
entropy formula (equivalently $7\log(8/7)+8/5<4\log2$), and $2^n\le M$ for large $n$ since $L\ge\log n$.
All splits are mapped by letter permutations to corresponding
splits. The helpers for one size and the ordinary oriented gates
for that size are separate invariant families.

Before the all-singleton step, $x=n/k\ge8$ increases at each step
to at least $xd/2$, since the largest piece has size at most
$2k/d$. The integer $d$ is at least four until termination. For
large $x$, two successive nonterminal steps give a value at least
$\exp(x)$, using $d\ge\exp(x/5)/2$ in each. Hence at most
$O(\st n)$ levels are required here. This proves the remaining
upper bounds in Theorem~\ref{thm:depth}.

\section{Independent signs and weaker row actions}\label{sec:signs}

Two orbits for actions on different coordinates can intersect.
For example, the orbit of an input entry under row permutations
and that under column permutations intersect in the entry itself.
Thus adding the chain bounds for several coordinates requires a
separate argument. We first treat this issue and then relax the
group hypothesis.

\subsection{Adding charges in a product orbit}

Let $\prod_{i=1}^\ell S_{m_i}$ act on input symbols and suppose
every $G_i=A_{m_i}$ lifts, with the specified action on its own
coordinate. All of $G=\prod_i G_i$ then lifts by composition.
For each individual symmetric factor assume input supports of
size at most a fixed $c$. Put $m_*=\min_i m_i$. We allow the
number of factors to depend on $m_*$.

\begin{theorem}\label{thm:add}
If the output expression moves under an odd permutation of each
coordinate separately, then as $m_*\to\infty$ the number of
distinct expressions is at least
\[
                      (1-o(1))\sum_{i=1}^\ell 2^{m_i}.
\]
The error is uniform in $\ell$.
\end{theorem}
\begin{proof}
In coordinate $i$ with all orbits of size at most $2^{m_i}$
select the orbits in \eqref{eq:sum}, with $n$ replaced by $m_i$.
Charge each its full size. If a larger orbit exists, select just
one such orbit and charge it $2^{m_i}$. The total for coordinate
$i$ is at least $(1-\epsilon(m_*))2^{m_i}$ for a common
$\epsilon(m_*)\to0$. The selected orbit sizes within a coordinate
are all different.

Fix a $G$-orbit $O$. Each factor is normal in $G$, so the size
of the $G_i$-orbit of a point is constant throughout $O$. Thus
there is at most one selected orbit inside $O$ from each $i$.
Restrict to the coordinates charged in $O$ and take $H$ to be
the stabilizer of a point of $O$ in their product. Let $N$ be
the index of this stabilizer in that product. We have $N\le|O|$.
Write $P_i$ for the projection of $H$ and $K_i=H\cap G_i$.
The individual charge satisfies
\[
             c_i\le [G_i:K_i],\qquad c_i\le 2^{m_i}.
\]

Partition the charged coordinates into $R$ with $P_i<G_i$ and
$F$ with $P_i=G_i$. A proper subgroup of $A_{m_i}$ has index
at least $m_i$, since the coset action is faithful by simplicity
and $m_i!/2>(m_i-1)!$. For $i\in R$ the kernel of projection of
$H$ away from $i$ has size $|K_i|$. Bounding the image by the
product of the other projections gives
\[
        N\ge [G_i:K_i]\!\!\prod_{j\in R\setminus\{i\}}[G_j:P_j]
          \ge c_i m_*^{|R|-1}.
\]
Hence $\sum_{i\in R}c_i\le N$ when $R\ne\varnothing$.

For $i\in F$ the subgroup $K_i$ is normal in $G_i$ and cannot
equal $G_i$ because the selected orbit is nontrivial. Therefore
$K_i=1$. The kernel of projection of $H$ to $R$ has normal
projection in each $G_i$, $i\in F$. Its nontrivial projections
form a subdirect product described by
Lemma~\ref{lem:subdirect}. There is no singleton diagonal since
each $K_i=1$. Its order is at most
$\prod_{i\in F}\sqrt{|G_i|}$, giving
\[
                          N\ge\prod_{i\in F}\sqrt{|G_i|}.
\]
Since $2^m/\sqrt{|A_m|}\to0$ and the product of any nonempty
list of reals at least two dominates their sum, the charges from
$F$ total $o(N)$ uniformly. The convention when $F$ is empty
is simply zero charge. Thus each full orbit receives charge at
most $(1+o(1))|O|$. Summing over $O$ proves the theorem.
\end{proof}

With independent even rows and columns, the two missing single
signs on permutation matrices give the last statement of
Theorem~\ref{thm:orientation}. The same test applies to any
number of disjoint row blocks. In the latter case, computing
individual block summaries by Proposition~\ref{prop:upper}
and reading any untouched rows in order recovers the entire
product orbit. This gives a matching unrestricted upper bound
up to lower order terms and the cost of gathering the rows.
When columns are also independently permuted, the row values
themselves transform. The block-summary upper bound does not
therefore give a matching construction for the two-index action.

\begin{remark}[Sign vectors]
The stabilizer of the output expression in $\prod_i S_{m_i}$
contains $G$. It is the inverse image of a linear subspace of
$\FF_2^\ell$ under the vector of permutation signs. Each
coordinate unit outside this subspace can be charged in
Theorem~\ref{thm:add}. A nonzero output transformed by a sign
character over a field of characteristic different from two
rules out every sign vector on which that character is negative.
There may be further syntactic exclusions. For a diagonal
permutation on $q$ copies of a row block of size $m$ the
determinant character is $\sgn^q$. Odd $q$ gives the degree-$m$
orientation bound. For even $q$ the character is trivial, and
under this action alone an unrestricted gate can read the
multiset of aligned $q$-tuples of rows, which determines the
entire symmetric orbit.
\end{remark}

\subsection{Index of the row group}

\begin{corollary}\label{cor:index}
Let $H\le A_n$ have row action on a circuit computing determinant
on permutation matrices in characteristic different from two.
Assume $H$ lifts, and put $D=[A_n:H]$.
\begin{enumerate}
\item If $D<\min\{\binom nk,B_n/2\}$ with $1\le k\le h$, then
the size is at least $(1-o(1))2^{n-k+1}$.
\item If $D=\exp(o(n))$, size is at least $2^{n-o(n)}$. If
$D<n^d$ for fixed positive integer $d$, it is at least
$(1-o(1))2^{n-d}$.
\item If $D\le\exp(Cn)$ for a fixed $C$, size is
$2^{\Omega_C(n)}$ or larger.
\end{enumerate}
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:smindex} in the first case $H$ contains a
supported $A_m$ for $m\ge n-k+1$. Test on the identity and a
transposition within this support. For subexponential index take
$k=\lceil\epsilon n\rceil$ for each fixed $0<\epsilon<1/2$, and
then let $\epsilon$ decrease to zero. For the polynomial estimate
take $k=d+1$. For the last assertion apply Lemma~\ref{lem:far}
using $[S_n:H]=2D$. It gives a supported alternating group of
degree at least $c_1 n(2D)^{-2/n}$, with absolute $c_1>0$,
once this expression exceeds one. Apply the one-action theorem.
\end{proof}

\subsection{Partial coverage}

One can measure how much of a symmetric orbit is already present
without assuming the existence of lifts. For the finite set of
realized expressions $\cE$ define
\[
                p_e=\Pr_{\sigma\in A_n}[\sigma e\in\cE]
                    =\frac{|\cE\cap A_n e|}{|A_n e|}.
\]
In particular $p_e>0$. Let $f$ be an $A_n$-invariant target
on a stable domain that changes under some odd permutation, with
the same bounded input supports as before. Suppose that at every
input the value of $\sigma e_0$ equals $f$ with probability
strictly greater than $1/2$ under a uniform $\sigma$.

\begin{proposition}\label{prop:coverage}
Under these hypotheses,
\[
   \sum_{e\in\cE}\frac1{p_e}\ \ge\ (1-o(1))2^n,\qquad
   \max_{e\in\cE}\frac{|\cE\cap A_n e|}{p_e}
                  \ \ge\ (2-o(1))B_n .
\]
With an upper bound $M$ on the latter maximum, the depth bounds of
Theorem~\ref{thm:depth} hold with one level subtracted.
\end{proposition}
\begin{proof}
Take the union of the renamed expression DAGs and use a single
strict-majority gate on all renamed roots, retaining multiplicity
and using a fixed default if no value wins. Its value is $f$.
The graph with this new gate is $A_n$-symmetric. Each orbit
$O$ represented in $\cE$ contributes exactly $|O|$ to the
displayed sum, since every expression in $O\cap\cE$ contributes
$|O|/|O\cap\cE|$. This is the size of the completed family
before the additional output gate. Its maximum orbit is the
displayed maximum, and the new gate is fixed. The extra gate
costs one in size and at most one in depth. Theorems
\ref{thm:orientation} and \ref{thm:depth} apply.
\end{proof}

Exact computation satisfies the hypothesis. On permutation
matrices, average error below one quarter suffices because the
two $A_n$-orbits have equal size, so error is below one half on
each. A uniform lower bound $p_e\ge p$ gives a size bound
$(1-o(1))p2^n$. In contrast an arithmetic mean close to one
can arise from padding. Gather all rows using fixed ports, feed
the result to one ordered gate computing the target, and pass its
answer to a projection gate with many distinct fixed constants.
Only the last two expressions need move outside the family, yet
they can have trivial stabilizer. The harmonic weighting records
this expense.

\section{Local symmetries for the permanent}\label{sec:local}

For a square matrix $X$ over a field put
\[
                      \per X=\sum_{\pi\in S_n}
                                     \prod_{i=1}^n X_{i,\pi(i)}.
\]
On Boolean matrices the integer value counts perfect matchings
between row and column labels. Although the classical counting
problem is complete for $\#\mathrm P$ \cite{Valiant}, this fact
alone supplies no lower bound for the present circuit model.
We will use logarithmic supports in the number of blocks, opposite
two matrices requiring linearly many blocks to distinguish.

\subsection{Supports in products of simple groups}

Let $G=S^b$, where $S$ is a finite nonabelian simple group, and
write $G_i$ for its individual factors. A block support of an
object $e$ in a $G$-set is a set $D\subseteq[b]$ such that
$\prod_{i\notin D}G_i$ fixes $e$. There is a least such support,
the set of coordinates whose individual factors fail to fix $e$.
This least support is constant on each $G$-orbit, since each
$G_i$ is normal.

\begin{lemma}\label{lem:blocksupport}
If $H\le S^b$ misses $t$ individual coordinate factors, meaning
$G_i\nleq H$ on exactly $t$ coordinates, then $[S^b:H]\ge2^t$.
In particular an orbit of size $u$ has a block support of size
at most $\log_2 u$.
\end{lemma}
\begin{proof}
Split the coordinates into $I$ where the projection of $H$ onto
that coordinate is full, and $J$ where it is proper. Its joint
projection $P$ to $I$ is a direct product of diagonals by
Lemma~\ref{lem:subdirect}. The projection $Q$ to $J$ has no
composition factor isomorphic to $S$. Indeed successive kernels
of the individual projections give a series whose factors embed
into proper subgroups of $S$, all smaller than $S$.

For completeness let $P_0=\{p\in P:(p,1)\in H\}$ and define
$Q_0$ similarly. Pairing the two components of elements of $H$
gives an isomorphism $P/P_0\simeq Q/Q_0$, since two possible
choices for the other component differ precisely by the corresponding
kernel. A nontrivial quotient of $P$ has a composition factor
isomorphic to $S$, so these quotients are trivial and $H=P\times Q$.
Each $J$-coordinate contributes an index factor at least two.
A diagonal class of size $d\ge2$ contributes $|S|^{d-1}\ge2^d$
and misses all $d$ of its individual factors. Singleton classes
miss none. Multiplication proves the assertion.
\end{proof}

For $S=A_5$ the conclusion can be sharpened to $[G:H]\ge5^t$.
Indeed the smallest proper index is five and $60^{d-1}\ge5^d$
for $d\ge2$. The coarser version suffices.

\subsection{Comparisons on whole blocks}

Fix disjoint five-element blocks $D_1,\ldots,D_b\subseteq[n]$
and $G=\prod_i A_{D_i}$, acting on both indices simultaneously.
Labels outside these blocks are fixed. A position on $U\subseteq[b]$
specifies $g_i\in A_{D_i}$ for each $i\in U$, together with the
identity on all fixed labels. It compares $X$ with $Y$ on $U$
if the partial permutation $g$ preserves entries in the sense
\[
                        X_{pq}=Y_{g p,g q}
\]
whenever both labels are in its domain. This includes every
entry between fixed labels. We call a family of such positions
a \emph{comparison family of capacity $k$} if it includes the
empty position on blocks, is closed under restriction, and any
position on fewer than $k$ blocks extends to one on any specified
additional block. We only require positions of size at most $k$.

\begin{lemma}[Transfer through a comparison family]\label{lem:transfer}
Suppose $X,Y$ admit a comparison family of capacity $k$. In
a $G$-symmetric circuit on matrix entries, assume that all
expressions have block supports of size at most $s$, where
$s\ge2$ and $2s\le k$. Then the outputs on $X$ and $Y$ agree.
\end{lemma}
\begin{proof}
Use least supports. The least support of a matrix variable is
the set of blocks meeting its pair of indices, and a constant
has empty support. If $e$ has support $U$, any position on $U$
determines the translated expression $g e$ by extending the
position to an arbitrary element of $G$. Two extensions differ
on the right by an element fixing $e$. We prove by induction on
height that every such position gives
\[
                           e(X)=(g e)(Y).
\]
This holds for input entries by the comparison condition.

For an internal expression let $G_{\overline U}$ denote the
product of the factors outside $U$. For each wire label partition
the children into $G_{\overline U}$-orbits. Multiplicities are
constant on each orbit. For a representative $f$ with support
$V$ extend the given position to $U\cup V$, possible since
$|U\cup V|\le2s$. Let $\gamma\in G$ be any completion of the
larger position. Every child in the orbit of $f$ has support $V$.
The map $f'\mapsto\gamma f'$ carries that orbit bijectively
to the corresponding orbit of children of $g e$ with unchanged
multiplicity. Indeed $\gamma e=g e$ and $G_{\overline U}$ is
normal. Different orbits may use different completions. Their
image orbits are disjoint because any two completions of the
parent position differ by an element of $G_{\overline U}$.
Restricted to $V$ this position gives the induction assertion
for every member $f'$ of the orbit. All labeled value multisets
therefore agree. At the root use the empty position.
\end{proof}

The fixed identity of a block is crucial here. Unlike arbitrary
point supports under $A_n$, all translates of a child have the
same block support. Thus a single comparison on $U\cup V$ works
for a whole child orbit. This is also why we can compare matrices
with fixed padding whose number of fixed labels is arbitrarily
large.

\section{Two directed matrices with a persistent gap}\label{sec:graphs}

We construct two Boolean matrices on the same labeled blocks.
Their local maps come from translations of bits. The integer
difference of their permanents is up to sign a pure power of
two, so a single pair works over all fields of characteristic
different from two.

\subsection{The base multigraph}

\begin{lemma}\label{lem:giant}
There is an absolute $\delta>0$ such that for every sufficiently
large integer $m$ there exists a connected cubic bipartite
multigraph on $v$ vertices, $m<v\le2m$, with its edges partitioned
into three perfect matchings, such that after deleting any at most
$\delta m$ vertices one component still has more than $m$ vertices.
\end{lemma}
\begin{proof}
On two classes of $m$ vertices take three independent uniform
perfect matchings. Parallel edges from different matchings are
distinct edges. Suppose removal of at most $\delta m$ vertices
leaves no component larger than $m$. For $\delta$ sufficiently
small there is a union of surviving components of size between
$m/2$ and $m$. Indeed use a component in this range if one exists.
Otherwise add components of size less than $m/2$ until the lower
threshold is reached. Let $A,B$ be the parts of this union, of
sizes $a,b'$. For each matching $\pi$ the image $\pi A$ differs
from $B$ in at most $\delta m$ points in symmetric difference.
Points of $\pi A\setminus B$ must have been deleted on the right,
and points of $B\setminus\pi A$ have deleted preimages on the
left. In particular $|a-b'|\le\delta m$.

For fixed $A,B$ the image $\pi A$ is a uniform $a$-subset.
A union bound on all $A,B$ bounds the probability of failure by
\[
 \sum_{a,b'}\binom ma\binom m{b'}
      \left(\frac{\sum_{j\le\delta m}\binom mj}{\binom ma}\right)^3 ,
\]
where $m/2\le a+b'\le m$ and $|a-b'|\le\delta m$. The logarithm
of a summand divided by $m$ is at most
\[
  H(b'/m)-2H(a/m)+3H(\delta)+O(\log m/m).
\]
At $\delta=0$ the entropy expression is uniformly negative on
$a/m=b'/m\in[1/4,1/2]$. Compactness and continuity give the same
strict bound, possibly smaller in magnitude, for some fixed
$\delta>0$. There are at most $(m+1)^2$ summands. Hence a choice
with the required deletion property exists.

Take the original component of size greater than $m$. It is
unique, inherits the three perfect matchings, and every subsequent
component larger than $m$ must lie inside it.
\end{proof}

Denote the base by $\Gamma=(V,E)$, with $|V|=v$ and $|E|=3v/2$.
Fix one of its perfect matchings $F$. Orient every cycle of the
other two matchings in cyclic order, including a pair of parallel
edges forming a two-cycle. There is exactly one incoming and one
outgoing cycle edge at each vertex.

\subsection{Labels, twists and incidences}

Let $z\in\FF_2^V$. At a vertex $u$ denote its three incident
edges by $E(u)$; the edges are distinguished even in a parallel
pair. There are four \emph{inner} labels at $u$, namely
\[
    (u,s),\qquad s\in\FF_2^{E(u)},\qquad
                     \sum_{e\in E(u)}s_e=z_u.
\]
There is also a balance label $c_u$ at $u$ and a pair of bit labels
$e_0,e_1$ at every edge $e$. Use a directed graph with the $4v$
inner labels on one side and the $v+2|E|=4v$ other labels on
the opposite side. Its forward arcs go from $(u,s)$ to $c_u$ and
to $e_{s_e}$ for all three incident edges $e$.
Reverse arcs obey the following rules.
\begin{itemize}
\item Each $c_u$ points to all four inner labels at $u$.
\item For $e\in F$, the label $e_i$ points to the inner labels
at either endpoint having $s_e=i$.
\item For $e\notin F$, the label $e_i$ points only to the inner
labels at the head of the oriented edge having $s_e=i$.
\end{itemize}
The adjacency matrix, with sources as rows, is denoted by $X(z)$.
The forward and reverse arc matrices $P(z),Q(z)$ are square,
and
\begin{equation}\label{eq:cross}
      X(z)=\begin{pmatrix}0&P(z)\\Q(z)&0\end{pmatrix},
      \qquad \per X(z)=\per P(z)\cdot\per Q(z).
\end{equation}
The product holds since any contributing permutation sends both
sides bijectively to the opposite side. We compare $z=0$ with a
twist $z^*$ that is one at a single vertex and zero elsewhere.

\begin{remark}
Using $P(z)^{\mathsf T}$ for the reverse relation would give
$(\per P(z))^2$. A difference $a-b$ that is a unit modulo an
odd prime need not yield a nonzero difference of squares since
$a+b$ can vanish. Our choice of $Q$ depends only on the base,
the designated matching, the cycle orientations and the same
local bit tests as $P$. This preserves the comparisons while
controlling the second factor directly.
\end{remark}

\subsection{Counting the reverse matchings}

In a matching for $Q(z)$, exactly two incoming cycle-bit labels
and the balance label must land at the four inner labels of $u$.
The fourth preimage must be one of the two bit labels for its
matching edge. Each matching edge therefore assigns one bit to
each endpoint, in either order. There are $2^{v/2}$ choices.

At a vertex with those assignments fixed there are two choices
of inner label to receive the assigned matching bit, since fixing
one coordinate in a parity triple leaves two triples. The two
classes distinguished by the incoming cycle bit originally have
size two each. After this first choice they have sizes one and
two in some order. Consequently the incoming cycle-bit labels
have two choices in total and the balance receives the one
remaining inner label. All vertices act independently at this
stage. Thus
\begin{equation}\label{eq:rev}
                 \per Q(z)=2^{v/2}4^v
\end{equation}
for every twist $z$.

\subsection{Counting the forward difference}

A matching for $P(z)$ uses one balance label at each vertex.
For every incidence $u\in e$, record the number $a(u,e)$ of
edge-bit labels of $e$ used by inner labels at $u$. The record
satisfies
\[
 \sum_{u\in e}a(u,e)=2,\qquad
 \sum_{e\in E(u)}a(u,e)=3.
\]
Call it uniform if every incidence is used once. For a nonuniform
record, some incidence $(u,e)$ has $a(u,e)=0$. We show that the
numbers of matchings with this record agree for $z=0$ and $z=z^*$.

Moving a twist along a path is a relabeling. Swap the two bit
labels at every path edge and flip the coordinate of that edge in
the triples at both endpoints. The total parity changes only at
the two path endpoints, so one may move the unique twist to $u$.
All records are preserved. Now change the coordinate of $e$ in
the triples at $u$ alone, keeping all bit labels fixed. This
removes the twist and preserves every matching with the specified
record, because none of its arcs uses the affected incidence.
Both moves are invertible, even if the original path traversed $e$.
This argument only needs connectivity.

For a uniform record choose, for each edge, which endpoint requests
zero and which requests one. At $u$ let $d_u$ be the XOR of its
three requested bits and $z_u$. Translating the three requested
bits to zero reduces the local count to assigning three distinct
triples of parity $d_u$ to the three requested zero coordinates.
The fourth triple is assigned to the balance. When $d_u=0$, each
of the three weight-two triples can serve only its unique zero
coordinate. Either all three do so, or the all-zero triple replaces
exactly one of them. This gives four choices. When $d_u=1$, the
all-one triple can only serve the balance. The three weight-one
triples must derange the positions of their ones, giving two
choices. Thus the local factors are
\[
                               f(0)=4,\qquad f(1)=2.
\]

Over all choices of which bit goes to each endpoint, the vector
$d$ ranges over the affine hyperplane
\[
                      \sum_{u\in V}d_u=|E|+\sum_{u\in V} z_u
                             \quad\text{in }\FF_2.
\]
Switching an edge assignment toggles its two endpoints. These
pair vectors span the even subspace by connectivity, since a path
gives the sum of its endpoint vectors. The map is affine with
linear part of rank $v-1$, so each vector in its image occurs
$2^{|E|-v+1}$ times. Subtracting the uniform counts of opposite
total parity now gives
\begin{align*}
 |\per P(0)-\per P(z^*)|
  &=2^{|E|-v+1}\left|\sum_{d\in\FF_2^V}
                            (-1)^{\sum d_u}\prod_u f(d_u)\right|\\
  &=2^{|E|-v+1}(4-2)^v=2^{|E|+1}.
\end{align*}
The exponents in $(-1)^{\sum d_u}$ use the integer representatives
of the bits. Combining with \eqref{eq:cross} and \eqref{eq:rev}
yields the integer identity
\begin{equation}\label{eq:gap}
               |\per X(0)-\per X(z^*)|=2^{4v+1}.
\end{equation}
In particular none of the arithmetic during the count requires
division in the target field.

\subsection{Realizing the local maps by even permutations}

We place the four inner labels at $u$ together with $c_u$ in one
five-element block. To identify the two parity fibers with the
same four labels, enumerate the even triples once and identify
the triples of parity $z^*_u$ with them by addition of a fixed
vector of parity $z^*_u$. Any translation taking the first fiber
to the second now acts as an even translation on the four-element
vector space of even triples. It is the identity or a product of
two disjoint transpositions. The balance is fixed. For each edge,
place its bit pair in another block and add three new labels with
isolated loops. Whenever the two bit labels are interchanged, swap
two specified dummy labels as well. This again gives an even
permutation. The padding labels have no incidence with the other
labels.

Take $m=\lfloor b/5\rfloor$ in Lemma~\ref{lem:giant}. At most
$5v/2\le5m\le b$ blocks are used, and $v>m=\Omega(b)$. Put
isolated loop labels everywhere else, including unused blocks.
Choose the same block identifications for both padded matrices
$X,Y$. The difference \eqref{eq:gap} is unaffected because each
added loop is forced in a contributing permutation.

\begin{lemma}\label{lem:positions}
The matrices $X,Y$ admit a comparison family of capacity
$k=\lfloor\delta m/2\rfloor$.
\end{lemma}
\begin{proof}
For a position delete the base vertex of each occupied vertex
block and the two endpoints of each occupied edge block. Ignore
padding. At most $2k\le\delta m$ vertices are deleted, so there is
a unique surviving component larger than $m$. These components
are nested under increasing deletion, since a component after
further deletion lies inside an old component.

Use a vector $\xi\in\FF_2^E$ of bit translations with a single
defect $w$ in this giant component, so
\begin{equation}\label{eq:defect}
            \sum_{e\in E(u)}\xi_e=z^*_u+\Ind_{\{u=w\}}
                         \qquad(u\in V).
\end{equation}
On an occupied vertex block translate the triples by the incident
bits of $\xi$, using the fixed identification above. On an
occupied edge block translate its bit labels by $\xi_e$ with the
specified dummy correction. Unused padding blocks have the
identity map. These rules give even permutations on all occupied
blocks since no occupied vertex is defective. They preserve
all entries on the matched blocks: a tested coordinate and the
corresponding bit label receive the same translation, and the
base incidence, direction, matching membership and balance
relations are unchanged. They preserve nonincidence for the same
reasons. Dummy loops remain dummy loops.

Allow all positions of size at most $k$ obtained this way.
Initially $\xi=0$ works with defect at the twisted vertex.
Forgetting occupied blocks keeps the old defect in the enlarged
giant component. To extend by one block, calculate the new giant
component after the additional deletion. Move $w$ to any vertex of
this new giant by a path in the old giant. Toggling the bits along
that path replaces the defect at its start with the defect at its
end by \eqref{eq:defect}. No old occupied vertex is incident to a
path edge and no occupied edge lies on the path. Thus all old
maps are preserved. The new block receives its map from the new
translation. This proves the extension property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:per}]
If the maximum expression orbit were less than $2^{k/2}$, then
Lemma~\ref{lem:blocksupport} would give supports of size at most
$\lfloor k/2\rfloor$. For large $b$ this is at least two.
Lemmas~\ref{lem:positions} and \ref{lem:transfer} would force
equal outputs on $X,Y$. Equation~\eqref{eq:gap} contradicts
this in every field of characteristic different from two. Since
$k=\Omega(b)$ the asserted orbit bound follows. The group
$A_n$ on both indices simultaneously contains the indicated
product with $b=\lfloor n/5\rfloor$, so it has the same lower
bound with exponent linear in $n$.
\end{proof}

For comparison, Ryser's formula \cite{Ryser} gives an arithmetic
construction
\[
              \per X=\sum_{U\subseteq[n]}(-1)^{n-|U|}
                               \prod_{i=1}^n\sum_{j\in U}X_{ij}.
\]
Indeed a map $[n]\to[n]$ appearing in the expansion cancels by
inclusion-exclusion unless its image is all of $[n]$. For the
block group a subset has at most $\binom5j\le10$ choices in a
block where it has $j$ labels. Gates indexed by a subset and at
most two additional labels have orbit at most $25\cdot10^b$.
The natural permutations of the resulting circuit therefore
give the claimed upper bound on expression orbits. The total
number of gates can still be exponential in $n$ when $b$ is small.

\section{Matching coefficients at intermediate degrees}\label{sec:matching}

The linear block requirement in the preceding proof can be
combined with the small-index estimate for $A_n$ even when the
active set occupies a vanishing fraction of the input.
For $1\le j\le n$ put
\[
 \begin{split}
 P_{n,j}(X)&=\sum_{|U|=j}\per X[U,U],\\
 M_{n,j}(X)&=\sum_{|U|=|V|=j}\per X[U,V].
 \end{split}
\]
The first polynomial is the coefficient of $t^{n-j}$ in
$\per(tI+X)$. This follows by selecting $n-j$ fixed points
contributing their $t$ term. The second weights all matchings of
size $j$ of a bipartite graph.

\begin{theorem}\label{thm:matching}
For either polynomial, the minimum maximum expression orbit under
simultaneous $A_n$ symmetry in characteristic different from two is
\[
                         \exp\big(\Theta(j\log(1+n/j))\big),
\]
uniformly for $1\le j\le n$. The lower bound applies on Boolean
inputs with unrestricted multiset gates. The upper bound holds
even for the total size of arithmetic circuits with simultaneous
$S_n$ symmetry.
\end{theorem}
\begin{proof}
For large $j$ take the two matrices of Section~\ref{sec:graphs}
with dimension $j$ and $b=\lfloor j/5\rfloor$. Place them on
$j$ active labels of $[n]$ and make all outside entries zero.
A contributing minor must select all active rows and columns.
Both polynomials therefore distinguish the pair by
\eqref{eq:gap}. The comparison family on the $b$ blocks extends
unchanged, since all additional labels are fixed and their
entries zero. Its capacity is at least $c_2j$ for some absolute
$c_2>0$.

Let $r=\lfloor c_3j\rfloor$ for a sufficiently small fixed
$c_3>0$ so $2r\le c_2j$, $r\le n/4$. Suppose all $A_n$-orbits
of expressions have size less than $\binom nr$. For large $n$
this threshold is below $B_n/2$. Lemma~\ref{lem:smindex} gives
each expression a set of fewer than $r$ letters outside which
every even permutation fixes it. At most $r$ of the prescribed
blocks meet that set. Therefore each expression has a block
support of size at most $r$ under the smaller product group.
Lemma~\ref{lem:transfer} contradicts the gap. Hence the maximum
orbit is at least
\[
            \binom nr\ \ge\ (n/r)^r
                    \ \ge\ \exp\big(c_4 j\log(1+n/j)\big)
\]
for some absolute $c_4>0$ and all sufficiently large $j$.
For bounded $j$ both functions depend on a diagonal variable,
as seen by taking a diagonal matrix supported on exactly $j$
ones and switching one of them off. Its orbit has size $n$,
which gives the lower bound after decreasing $c_4$.

For the upper bound use Ryser's formula on every indicated
submatrix, with gates indexed by the relevant subsets and labels.
Simultaneous permutations take the circuit to itself. The size
is at most $\binom nj^2 2^j\operatorname{poly}(n)$. The inequalities
$\binom nj\le(en/j)^j$ and
$j\log(1+n/j)\ge\log(1+n)$ prove the stated uniform upper bound.
\end{proof}

\section{Equivariant determinantal representations}\label{sec:pencil}

A second application uses the actual block maps, rather than just
the lower bound on their number. Let $K$ be a field and $G=A_5^b$
as in Theorem~\ref{thm:per}. Write $L$ for a $D$ by $D$ matrix of
affine forms in the $n^2$ entries of $X$ with coefficients in $K$.
We consider two hypotheses separately.
\begin{enumerate}
\item\label{item:perm} For every $g\in G$ there exists a
permutation matrix $P_g$ such that
$L(gX)=P_g L(X)P_g^{-1}$. No compatibility between the choices
of $P_g$ is imposed.
\item\label{item:mono} There is a group homomorphism
$\rho:G\to\mathrm{GL}_D(K)$ whose values are monomial matrices,
meaning exactly one nonzero entry per row and column, such that
$L(gX)=\rho(g)L(X)\rho(g)^{-1}$ for all $g$.
\end{enumerate}
The identities are identities of affine pencils. Agreement for all
Boolean $X$ would imply the same identities, by testing at zero and
each matrix unit. In the second case scalar factors on each line
are allowed, but the representation law matters.

\begin{theorem}\label{thm:pencil}
Under either hypothesis there is an absolute $c_5>0$ such that
if $b$ is large and $D<2^{c_5b}$, then the two matrices $X,Y$
of Section~\ref{sec:graphs} satisfy
\[
           \det(tI-L(X))=\det(tI-L(Y))\quad\text{in }K[t].
\]
In particular if $\operatorname{char}K\ne2$ and $\det L$ agrees
with permanent on all Boolean matrices, then $D\ge2^{c_5b}$.
The order lower bound also holds when the pencil and its
equivariance are over $K((z))$ and a specified Laurent coefficient
of the determinant agrees with permanent on the Boolean cube.
\end{theorem}

\subsection{Permutation lifts}

For hypothesis~\ref{item:perm} replace each distinct scalar in
the coefficient arrays of $L$, including the constant terms, by
its own indeterminate. Equal coefficients receive the same
indeterminate. The formal permutation conjugacies remain valid,
as each involves only equalities of coefficients. Use the
characteristic-zero rational function field in these indeterminates.
Equality of the characteristic polynomials at the two Boolean
inputs in this field implies equality as polynomials over $\ZZ$ in
the indeterminates and $t$. Thus the original equalities follow by
specializing over any field.

Here is a direct circuit argument over the rational function field,
as in the simultaneous-symmetry determinant construction
\cite[Section 4]{DW25}. Form each lifted matrix entry by an unordered
sum of coefficient times input products and a constant term. Keep
one slot for every entry of $X$. For each $g$ the chosen
permutation $P_g$ permutes the two output labels of these forms,
and $g$ permutes the two input labels. The orbit under $G$ of
an individual input entry has at most $25$ elements. Consequently
all expressions used in the affine stage have orbit at most
$25D^2$, independent of the number of unused fixed input labels.

Compute the first $D$ powers of the lifted matrix by repeated
matrix multiplication. The inner product computing an entry uses
one unordered sum over its contracted index. For each fixed power
the expressions involved are indexed by at most three output
labels. Conjugation by $P_g$ sends these expressions to the
corresponding expressions on the translated labels. The power
traces, denoted by $p_i$, are unordered sums of diagonal entries.
If $\det(tI-A)=\sum_{j=0}^D c_jt^{D-j}$ with $c_0=1$, Newton's
identities give
\begin{equation}\label{eq:newton}
                  j c_j=-\sum_{i=1}^j c_{j-i}p_i .
\end{equation}
This follows, for example, by logarithmically differentiating
$\det(I-uA)$ in formal series and using
$(I-uA)^{-1}=\sum_{i\ge0}u^i A^i$.
Each coefficient can be computed with fixed-index arithmetic
operations in characteristic zero. The traces are fixed by every
lift and the remaining gates using their values can be taken to be
fixed. For each desired output coefficient the whole circuit has
expression orbit sizes at most $25D^3$. Existence of the individual
lifts suffices by Lemma~\ref{lem:syntax}. For $D<2^{c_5b}$ with
$c_5$ sufficiently small, Lemmas~\ref{lem:blocksupport} and
\ref{lem:transfer} give equal values on the two inputs. The
specialization above proves the assertion in the first case.

\subsection{Transported vectors in the monomial case}

Suppose now that hypothesis~\ref{item:mono} holds. The action
permutes the $D$ coordinate lines. Put $s=\lfloor\log_2 D\rfloor$.
For each orbit $\mathcal O$ of lines choose a representative
line and a nonzero vector $v_{\mathcal O}$ on it. The line has a
block support $U_{\mathcal O}$ of size at most $s$, by
Lemma~\ref{lem:blocksupport}. The product of the individual
$A_5$'s outside that support fixes this vector as well. Indeed it
preserves the line and acts there by a scalar character, which
is trivial since that product is perfect.

For each tuple $\alpha$ of elements of the factors on $U_{\mathcal
O}$, extend the tuple by the identity elsewhere. The vector
$v_\alpha=\rho(\alpha)v_{\mathcal O}$ and its line $\ell_\alpha$
depend only on the tuple, even if another extension is chosen.
Use the pair consisting of the orbit and the tuple as a label for
this vector. We retain all labels, so several may represent vectors
on one line. The projection from labels onto lines of $\mathcal O$
has constant positive fiber cardinality $h_{\mathcal O}$, because
the left action on tuples by coordinatewise composition induces
the transitive action on the lines. In particular if a position
matches all blocks in $U_{\mathcal O}$, it transports every
label in the orbit by the same coordinatewise multiplication.

For labels $\alpha,\beta$ let $\lambda_X(\alpha,\beta)$ be the
coefficient from $v_\beta$ to $v_\alpha$ in $L(X)$. Explicitly
it is the coordinate of the projection of $L(X)v_\beta$ to
$\ell_\alpha$ in the basis $v_\alpha$ of that line. This includes
the case where the two lines coincide.

\begin{lemma}\label{lem:lambda}
If $2s+2\le k$, every position on the union of the supports of
$\alpha,\beta$ transports them to labels $\alpha',\beta'$ with
\[
                    \lambda_X(\alpha,\beta)
                         =\lambda_Y(\alpha',\beta').
\]
\end{lemma}
\begin{proof}
Write $U$ for the union, $g\in G$ for a completion of the
position and $K_U$ for the product of factors outside $U$. The
affine functional $\phi(Z)=\lambda_Z(\alpha,\beta)$ is
$K_U$-invariant by equivariance of the pencil and the fixed
vectors. Its coefficients are constant on each $K_U$-orbit of
input entry labels. By the same equivariance it suffices to show
$\phi(X)=\phi(g^{-1}Y)$.

Each orbit of entries uses a fixed row block and a fixed column
block, with the possible exception of individually fixed labels.
Extend the position to those at most two additional blocks and
let $\gamma$ complete this extension. The equality of entries
$X_{pq}=Y_{\gamma p,\gamma q}$ holds throughout the given
orbit. Since $g^{-1}\gamma\in K_U$, the sum of these entries for
$X$ is the sum on that orbit for $g^{-1}Y$. Multiplying by
the common coefficient and then summing over all orbits proves
the claim. The extra blocks may be chosen afresh for each orbit.
\end{proof}

\subsection{Closed walks and cancellation in positive characteristic}

Ordinary power traces alone need not determine the characteristic
polynomial in a field of small positive characteristic. We retain
more information by taking products in the commutative group ring
\[
                  R=\ZZ[K^\times].
\]
Write $\iota(u)=[u]$ for $u\ne0$ and $\iota(0)=0$. This map is
multiplicative but need not be additive. The additive group of $R$
is free abelian, so multiplication by a positive integer can be
canceled. There is a ring homomorphism $R\to K$ taking $[u]$ to
$u$. Denote entrywise application of $\iota$ to the original
coordinate matrix $L(X)$ by $\widetilde L_X$.

Fix an integer $r\ge1$ and an ordered list of $r$ line orbits.
Consider all sequences $\alpha_1,\ldots,\alpha_r$ of labels of
these types. With $\alpha_{r+1}=\alpha_1$ give each such sequence
the weight
\begin{equation}\label{eq:liftweight}
                 \prod_{i=1}^r\iota(\lambda_X(\alpha_{i+1},\alpha_i)).
\end{equation}
For $3s+2\le k$ the sum of these weights agrees for $X$ and $Y$.
Indeed start with a position on the support of the first label.
It maps the set of first labels bijectively to itself by left
multiplication. Keep the first support and the support of the
current label in the position. Extend to the next support, using
at most $3s$ blocks. This determines a bijection on all possible
next labels, and Lemma~\ref{lem:lambda} applies to the restriction
to the current and next supports. Forget blocks except those of
the first and new current labels and repeat. At the last step use
the retained first label to close the walk. For $r=1$ just apply
the lemma to the first label twice. The extension choices can
be fixed separately at each prefix before choosing the next label.
Thus the resulting correspondence is a bijection on sequences,
by induction on prefix length, and preserves \eqref{eq:liftweight}.

If $v_{\alpha_i}$ is a scalar multiple $a_i$ of the usual basis
vector of its line, the coefficient on a step is the original
coordinate entry times $a_i/a_{i+1}$. The scalar ratios around
a closed walk multiply to one. By multiplicativity they cancel
in \eqref{eq:liftweight}, also when a zero entry makes both
products zero. This holds even if one line is visited repeatedly
with unrelated choices of vectors at the visits. Thus, for the
fixed itinerary of orbits, the sum over labels equals the sum
over underlying line walks multiplied by
$\prod_{i=1}^r h_{\mathcal O_i}$. This positive integer cancels
in $R$. Summing over itineraries gives
\[
                        \tr(\widetilde L_X^r)=\tr(\widetilde L_Y^r)
                                  \qquad(r\ge1).
\]

Apply \eqref{eq:newton} to the two lifted matrices. These are
polynomial identities over every commutative ring, either by
the formal differentiation argument or by first proving them
on a characteristic-zero generic matrix. Induction on $j$ and
additive torsion-freeness give equality of the characteristic
coefficients in $R$. Applying $R\to K$ gives the desired equality
over $K$. For sufficiently small absolute $c_5$ the inequality
$D<2^{c_5b}$ implies $3s+2\le k$. This completes the second case.
Finally the two original permanents differ in every characteristic
other than two by \eqref{eq:gap}. The argument applies verbatim
over $K((z))$, where equality of series forces equality of each
specified coefficient. This proves Theorem~\ref{thm:pencil}.

\section{Further questions}

The orientation theorem counts a full central band of disjoint
orbits. The construction computing summaries realizes that band
to first order in total size. Determining the next term would
require controlling what happens outside the forced band. It
would also be useful to know whether a circuit close to the
minimum size must compute summaries with a prescribed semantic
meaning. The proof identifies stabilizers, leaving the values
at the corresponding gates unspecified.

For independent row and column actions Theorem~\ref{thm:add}
gives an additive cost. It leaves open how much extra size is
needed to reconcile the two systems of oriented gates. Even in
the one-sided case a leading constant for arithmetic circuits
would need additional ideas, since our gates may sort and return
multisets. Another question is whether the minimum depth at a
given orbit budget can be attained with near-minimal total size.

For permanent, the five-element blocks have two separate roles.
Their alternating groups are nonabelian simple, and they permit a
four-label parity fiber and a fixed balance label. Smaller blocks
would require a different support or comparison mechanism.
The permanent gap vanishes in characteristic two. The determinant
coincides with the permanent there and the row permutation
character is also trivial. Neither lower bound here resolves
that case. For monomial conjugation it is natural to ask whether
the compatibility of the lifts can be weakened to individual
existence as in the permutation case.

\paragraph{Disclosure.}
The mathematical development, drafting, literature search and
proof review used substantial generative AI assistance from
OpenAI Codex. The manuscript has no claim of formal verification
or independent peer review.

\end{document}